\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Alternating circuits in balanced red-blue graphs and swap distance between degree-sequence realizations},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\maxC}{\operatorname{maxC}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\BC}{\mathrm{BC}}

\title{Alternating circuits in balanced red-blue graphs\\ and swap distance between degree-sequence realizations}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
By a theorem of Erd\H{o}s, Kir\'aly and Mikl\'os, two realizations of one degree sequence on $n$ vertices whose edge sets differ in $2H'$ edges are at swap distance $H'-\maxC(R)$, where $\maxC(R)$ is the largest number of circuits in a decomposition of their red-blue symmetric difference $R$ into color-alternating circuits. Every balanced red-blue graph on $n$ vertices with $e\ge1$ edges has $\maxC\ge e^2/(48n^2)$ and an alternating circuit of length at most $24n^2/e$, and, if bipartite, $\maxC\ge e^2/(12n^2)$ and an alternating cycle of length at most $6n^2/e$. Hence the swap distance is at most $H'-H'^2/(12n^2)$. For every $n\ge4$, the largest number of edges of a balanced red-blue graph on $n$ vertices with $\maxC=1$ is the largest even integer at most $3(n-1)/2$. We determine $\maxC$ for a two-parameter family. Consequently, two of their conjectured inequalities fail as stated in their arXiv version~3, one for every $n\ge12$ and one for infinitely many $n$.
\end{abstract}

\section{Introduction}

All graphs are finite and simple. Let $G_1,G_2$ be two realizations of a degree sequence $(d_1,\dots,d_n)$ on the vertex set $[n]$. A \emph{swap} replaces two edges $ac,bd$ of a realization, where $a,b,c,d$ are distinct and $bc$, $ad$ are not edges, by $bc$ and $ad$; it keeps all degrees. Petersen proved that every two realizations are joined by a sequence of swaps (as cited in~\cite[Sect.~2]{EKM}); $\dist(G_1,G_2)$ is the smallest number of swaps needed. Swaps are the moves of the Markov chain commonly used to sample realizations of a degree sequence, and $\dist(G_1,G_2)$ is the distance between $G_1$ and $G_2$ in the graph whose vertices are the realizations and whose edges are single swaps.

Color the edges of $E(G_1)\setminus E(G_2)$ red and those of $E(G_2)\setminus E(G_1)$ blue. The resulting red-blue graph $R=R(G_1,G_2)$ is \emph{balanced}: every vertex has as many red as blue edges. Write $H'=|E(G_1)\triangle E(G_2)|/2$ for the number of red edges (the notation of~\cite{EKM}) and $e=2H'$ for the number of edges of $R$. Conversely, every balanced red-blue graph $R$ on $[n]$ is $R(G_1,G_2)$ for $G_1=$ its red edges and $G_2=$ its blue edges. An \emph{alternating circuit} of $R$ is a closed trail $v_0v_1\cdots v_{2k}=v_0$ (distinct edges, vertices may repeat) whose edge colors alternate, also between the last and the first edge; an \emph{alternating cycle} is an alternating circuit without repeated vertices. Every balanced red-blue graph decomposes into alternating circuits~\cite[Prop.~2.1]{EKM}, and $\maxC(R)$ denotes the largest number of circuits in such a decomposition~\cite[Def.~2.2]{EKM}.

\begin{theorem}[{\cite[Thm.~3.6]{EKM}}]\label{thm:identity}
For every two realizations $G_1,G_2$ of one degree sequence, \[\dist(G_1,G_2)=H'-\maxC(R(G_1,G_2)).\]
\end{theorem}

Erd\H{o}s, Kir\'aly and Mikl\'os proved that every circuit of a maximum decomposition has length at most $\tfrac32(n-1)$~\cite[Thm.~3.4(ii)]{EKM}, and conjectured the following~\cite[p.~13]{EKM}. In Conjecture~1 the letter $m$ counts the edges of the red-blue graph; in Conjecture~2 it is defined again, as $m=\tfrac12\sum_id_i$, the number of edges of a realization, and $m^*=\sum_i\min(d_i,n-d_i)$.

\begin{itemize}[leftmargin=2em,label=$\bullet$]
\item \textbf{Conjecture 1.} A balanced red-blue graph with $n$ vertices and $m\ge1$ edges has (i) an alternating circuit of length at most $3n^2/m$ and (ii) $\maxC\ge m^2/(6n^2)$.
\item \textbf{Conjecture 2.} For every two realizations $G_1,G_2$ of a degree sequence $(d_1,\dots,d_n)$, with $\dist=\dist(G_1,G_2)$: (i) $\dist\le H'(1-m/(3n^2))$; (ii) $\dist\le m^*(\tfrac12-m/(6n^2))$; (iii) $\dist\le m(1-m/(3n^2))$; (iv) $\dist\le 5n^2/24$.
\end{itemize}

Below, $f(n)$ denotes the largest even integer at most $3(n-1)/2$; so $f(n)=6j-2,\,6j,\,6j,\,6j+2$ for $n=4j,\,4j+1,\,4j+2,\,4j+3$.

\begin{theorem}[Packing]\label{thm:A}
Let $n\ge1$ and let $R$ be a balanced red-blue graph on $n$ vertices with $e\ge1$ edges.
\begin{enumerate}[(i)]
\item $R$ has an alternating circuit of length at most $24n^2/e$, and $\maxC(R)\ge e^2/(48n^2)$.
\item If $R$ is bipartite, $R$ has an alternating cycle of length at most $6n^2/e$, and $\maxC(R)\ge e^2/(12n^2)$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Swap distance]\label{cor:B}
Let $G_1,G_2$ be realizations of one degree sequence on $n\ge1$ labeled vertices. Then
\[
\dist(G_1,G_2)\le H'-\Big\lceil\frac{H'^2}{12n^2}\Big\rceil,
\]
and $\dist(G_1,G_2)\le H'-\lceil H'^2/(3n^2)\rceil$ if $E(G_1)\triangle E(G_2)$ is bipartite; the second bound holds also for two realizations of one bipartite degree sequence (prescribed degrees on the two fixed sides of a bipartite graph) and bipartite swaps (swaps whose new edges also join the two sides).
\end{corollary}

\paragraph{Scope.} Theorem~\ref{thm:A} holds for every $n\ge1$ and every balanced red-blue graph with $e\ge1$ edges, with the explicit constants shown (lower bounds on $\maxC$, upper bounds on the length of a shortest alternating circuit); Corollary~\ref{cor:B} holds for every pair of realizations of every degree sequence. These constants are weaker than those of Conjecture~1 by the factor $8$ (by $2$ for bipartite $R$), so this does not prove Conjecture~1, nor Conjecture~4 of Brualdi and Shen (Remark~\ref{rem:bs}). For $e\le32n$ the bound $\maxC\ge 2e/(3n)$ of~\cite[Thm.~3.4(ii)]{EKM} is at least as strong as the packing bound of Theorem~\ref{thm:A}(i), and its circuit length bound $\tfrac32(n-1)$ is at least as strong as $24n^2/e$ exactly when $e\le16n^2/(n-1)$; for dense bipartite $R$ a $4$-cycle bound is stronger than Theorem~\ref{thm:A}(ii) (Remark~\ref{rem:dense}).

\medskip
The proof of Theorem~\ref{thm:A} turns $R$ into an Eulerian digraph whose directed cycles are alternating circuits of $R$ (on the vertex set of $R$ if $R$ is bipartite, on two copies of it in general), and deletes shortest directed cycles one at a time, each of length at most $6N^2/M$ by the girth bound of Huang, Ma, Shapira, Sudakov and Yuster~\cite[Cor.~1.3]{HMSSY} for an Eulerian digraph with $N$ vertices and $M$ arcs; deleting cycles only while half of the arcs remain gives at least $M^2/(24N^2)$ cycles~\cite[p.~10]{HMSSY}, and comparing the sum of the lengths with an integral instead gives $M^2/(12N^2)$.

\begin{theorem}[Long unsplittable circuits]\label{thm:C}
For every $n\ge4$, the largest number of edges of a balanced red-blue graph on $n$ vertices with $\maxC=1$ is $f(n)$. Consequently, for every $n\ge4$ there are realizations $G_1,G_2$ of one degree sequence on $n$ vertices with $H'=f(n)/2$ and $\dist(G_1,G_2)=H'-1$.
\end{theorem}

The upper bound is~\cite[Thm.~3.4(ii)]{EKM}. The examples are cacti (connected graphs in which every block is a cycle; Section~\ref{sec:long}; for $n\equiv2\pmod4$ a cactus plus one isolated vertex), colored so that at every vertex lying on two cycles the two edges of each cycle have one color, different for the two cycles; the edge set of a closed trail in a cactus is a union of whole cycles, and an alternating circuit that uses one of two such cycles must pass through their common vertex from one to the other, so it uses every edge.

The bounce chain $\BC(r,t)$ (Definition~\ref{def:bc}) is a red clique and a blue clique on $t$ vertices each, joined by a chain of $r$ vertex classes of sizes $t-1,t,t-1,\dots,t-1$; consecutive classes, the cliques included, are joined by all edges between them, and these junctions are blue and red in turn, starting with blue at the red clique.

\begin{theorem}[Bounce chains]\label{thm:D}
For every odd $r\ge1$ and every integer $t\ge2$, the bounce chain $\BC(r,t)$ of Definition~\ref{def:bc} is a balanced red-blue graph on $n=(r+2)t-(r+1)/2$ vertices with $e=(r+2)t(t-1)$ edges in which every alternating circuit has length divisible by $2r+4$, and its edge set decomposes into $t(t-1)/2$ alternating circuits of length $2r+4$. Hence $\maxC(\BC(r,t))=t(t-1)/2$, its shortest alternating circuit has length exactly $2r+4$, and every two realizations $G_1,G_2$ of one degree sequence with $R(G_1,G_2)=\BC(r,t)$ satisfy $\dist(G_1,G_2)=(r+1)t(t-1)/2$.
\end{theorem}

In $\BC(r,t)$ an alternating circuit crosses the chain of classes from one end to the other and turns back only inside the red clique at one end and the blue clique at the other, which gives the divisibility; a labeling by $\mathbb Z_t$ gives the decomposition.

\begin{corollary}[Conjecture~2 as printed]\label{cor:E}
\begin{enumerate}[(i)]
\item For every $n\ge12$ there are realizations of one degree sequence on $n$ vertices violating Conjecture~2(i) as printed.
\item There are realizations of one degree sequence on $n=150$ vertices, and on $n=30s$ vertices for every integer $s\ge9$, violating Conjecture~2(ii) as printed.
\end{enumerate}
\end{corollary}

By Theorem~\ref{thm:identity}, Conjecture~2(i) with $m$ replaced by $e=2H'$ is Conjecture~1(ii); none of our examples violates that reading, or Conjecture~2(ii) with $m$ replaced by $e$. Printed Conjecture~2(i) holds for every $1\le n\le11$, and printed Conjecture~2(ii) for every $1\le n\le20$ (Remark~\ref{rem:small}). For even $n$, already $G_1=K_n-M_2$ and $G_2=K_n-M_1$, for two perfect matchings $M_1,M_2$ whose union is a Hamilton cycle (the example of~\cite[p.~12]{EKM}, in the complement form of Section~\ref{sec:conj2}), violate printed Conjecture~2(i) for every $n\ge16$: they have $H'=n/2$, $\maxC=1$ and $m=n(n-2)/2$, so $H'm=n^2(n-2)/4>3n^2$ (see the proof of Corollary~\ref{cor:conj2}). The cacti $C(n)$ (Definition~\ref{def:F}) give every $n\ge12$.

\paragraph{Credit.} Theorem~\ref{thm:identity} is~\cite[Thm.~3.6]{EKM}; for $0$-$1$ matrices with given line sums it is Walkup's theorem~\cite[Thm.~1]{Wal}; Bereg and Ito reprove it~\cite[Thm.~5]{BI}; and the abstract of~\cite{Wil} states that finding the minimum number of swaps is equivalent to finding the maximum size of a symmetric circuit partition of $G_1\triangle G_2$, and that computing the latter is NP-complete. Theorem~\ref{thm:A} is a consequence of the girth bound~\cite[Cor.~1.3]{HMSSY} and the orientations of Lemma~\ref{lem:orient}; we include it for Corollary~\ref{cor:B}. Lemma~\ref{lem:orient}(a) is the digraph $G(A-B)$ of Brualdi and Shen~\cite[p.~191]{BS}, so the cycle-length bound of Theorem~\ref{thm:A}(ii) follows from~\cite[Cor.~1.3]{HMSSY}; Lemma~\ref{lem:orient}(b) doubles vertices as Gale's representation of digraphs does~\cite[p.~7]{EKM}. Theorem~\ref{thm:C} raises $e$ from $n$, in the example of~\cite[p.~12]{EKM} (even $n$), to $f(n)$, which exceeds $n$ for every even $n\ge8$ (at $n=4,6$, $f(n)=n$). The tightness example of~\cite[p.~11]{HMSSY}, a chain of complete bipartite layers closed through gadget vertices, is the nearest construction to the bounce chains that we know.

To our knowledge, Theorem~\ref{thm:A}(i), the constant $1/12$ in Theorem~\ref{thm:A}(ii), the lower bound in Theorem~\ref{thm:C}, Theorem~\ref{thm:D} and Corollary~\ref{cor:E} are new.

\section{Packing alternating circuits}\label{sec:pack}

\begin{lemma}[Orientations]\label{lem:orient}
Let $R$ be a balanced red-blue graph on a vertex set $V$ with $|V|=n$ and $e$ edges.
\begin{enumerate}[(a)]
\item If $R$ is bipartite with a bipartition $V=U\cup W$, orient every red edge from $U$ to $W$ and every blue edge from $W$ to $U$. The resulting digraph $D$ on $V$ has no loops, no parallel arcs and no $2$-cycles, has $e$ arcs, is Eulerian (every vertex has in-degree equal to out-degree), and its directed cycles are alternating cycles of $R$.
\item In general, fix a decomposition of $R$ into alternating circuits and orient each circuit cyclically. Let $D$ have vertex set $V\times\{\mathrm r,\mathrm b\}$, an arc $(u,\mathrm r)\to(v,\mathrm b)$ for every red edge oriented $u\to v$ and an arc $(u,\mathrm b)\to(v,\mathrm r)$ for every blue edge oriented $u\to v$. (Read $(v,\mathrm r)$ as `at $v$, about to leave along a red edge', and $(v,\mathrm b)$ likewise for blue.) Then $D$ has $2n$ vertices and $e$ arcs, no loops, no parallel arcs and no $2$-cycles, it is Eulerian, and the edges of $R$ under every directed cycle of $D$ form an alternating circuit of $R$.
\end{enumerate}
In both cases, the cycles of every decomposition of the arc set of $D$ into directed cycles form a decomposition of $R$ into alternating circuits; in particular $\maxC(R)$ is at least the number of cycles in every cycle decomposition of $D$.
\end{lemma}

\begin{proof}
(a) A vertex $u\in U$ has out-degree equal to its red degree and in-degree equal to its blue degree, and the reverse holds on $W$; $R$ is balanced, so $D$ is Eulerian. Loops and parallel arcs do not occur because $R$ is simple, and a $2$-cycle would need a pair of vertices carrying both a red and a blue edge. Along a directed cycle the vertices alternate between $U$ and $W$, the arcs leaving $U$ are red and the arcs leaving $W$ are blue, so the colors alternate, also at the closing vertex; the vertices of a directed cycle are distinct.

(b) Each pass of an oriented circuit through a vertex $v$ enters $v$ by an edge of one color and leaves by an edge of the other color. If it enters by a red edge and leaves by a blue one, it contributes the arc into $(v,\mathrm b)$ (from the red edge) and the arc out of $(v,\mathrm b)$ (from the blue edge); if it enters by blue and leaves by red, it contributes one arc into and one arc out of $(v,\mathrm r)$. Every arc arises from exactly one pass at each end, so $D$ is Eulerian. Distinct edges give distinct arcs; two arcs between the same two vertices of $D$, in the same or in opposite directions, would come from two edges of $R$ on the same pair of vertices, which $R$ does not have; and no arc is a loop. Arcs leaving a vertex $(\cdot,\mathrm r)$ of $D$ come from red edges and arcs leaving $(\cdot,\mathrm b)$ from blue edges, and every arc goes from one kind of vertex to the other; so the edges of $R$ under a directed cycle of $D$ alternate in color, also between the last and the first, and they are distinct. They form an alternating circuit of $R$.

Finally, a decomposition of the arcs of $D$ into directed cycles maps to a family of alternating circuits of $R$ that uses every edge exactly once.
\end{proof}

\begin{theorem}[{Huang, Ma, Shapira, Sudakov, Yuster~\cite[Cor.~1.3]{HMSSY}}]\label{thm:hmssy}
Every Eulerian digraph $G$ with $N$ vertices and $M$ arcs has a directed cycle of length at most $6N^2/M$.
\end{theorem}

Here digraphs have no loops and no parallel arcs, $2$-cycles are allowed, and Eulerian means that every vertex has in-degree equal to out-degree~\cite[p.~2]{HMSSY}; connectivity is not assumed and $M\ge1$ is implicit.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $D$ be the digraph of Lemma~\ref{lem:orient}(b) in general, with $N=2n$, and of Lemma~\ref{lem:orient}(a) if $R$ is bipartite, with $N=n$; it has $N$ vertices and $e\ge1$ arcs. By Theorem~\ref{thm:hmssy}, $D$ has a directed cycle of length at most $6N^2/e$, that is, at most $24n^2/e$ in general and $6n^2/e$ in the bipartite case, and by Lemma~\ref{lem:orient} it is an alternating circuit of $R$ (an alternating cycle in the bipartite case).

For the packing, set $D_0=D$ and, as long as $D_i$ has an arc, let $C_i$ be a shortest directed cycle of $D_i$ and $D_{i+1}=D_i-E(C_i)$. Every $D_i$ is Eulerian (deleting a cycle lowers in- and out-degree of each of its vertices by one) and has the same $N$ vertices; a nonempty Eulerian digraph has a cycle, so the process stops at some $D_k$ without arcs, and $C_0,\dots,C_{k-1}$ decompose the arcs of $D$. Let $M_i=|E(D_i)|$ and $\ell_i=|E(C_i)|=M_i-M_{i+1}$. Theorem~\ref{thm:hmssy} applied to $D_i$ gives $\ell_iM_i\le 6N^2$ for every $i<k$. Since $x\le M_i$ on the interval $[M_{i+1},M_i]$, which has length $\ell_i$,
\[
6N^2k\;\ge\;\sum_{i<k}\ell_iM_i\;\ge\;\sum_{i<k}\int_{M_{i+1}}^{M_i}x\,dx\;=\;\int_0^{e}x\,dx\;=\;\frac{e^2}{2},
\]
so $k\ge e^2/(12N^2)$. By Lemma~\ref{lem:orient} the cycles $C_0,\dots,C_{k-1}$ give a decomposition of $R$ into $k$ alternating circuits, so $\maxC(R)\ge e^2/(12N^2)$, which is $e^2/(48n^2)$ for $N=2n$ and $e^2/(12n^2)$ for $N=n$.
\end{proof}

\begin{remark}[Eulerian digraphs; Brualdi and Shen's conjectures]\label{rem:bs}
The proof uses of $D$ only that it is an Eulerian digraph on $N$ vertices, and Theorem~\ref{thm:hmssy} allows $2$-cycles. So every Eulerian digraph with $N$ vertices and $M\ge1$ arcs (no loops, no parallel arcs) has at least $M^2/(12N^2)$ arc-disjoint directed cycles. For a bipartite Eulerian digraph with parts of sizes $p$ and $q$ this reads
\[
\frac{M^2}{12(p+q)^2}=\frac{pq}{3(p+q)^2}\cdot\frac{M^2}{4pq},
\]
while Brualdi and Shen conjectured at least $M^2/(4pq)$ arc-disjoint cycles~\cite[Conjecture~4, p.~195]{BS} (their digraphs have no parallel arcs~\cite[p.~191]{BS}). The factor $3(p+q)^2/(pq)$ equals $12$ when $p=q$ and exceeds $12$ otherwise.

Let $R$ be bipartite with $e\ge1$ edges and a bipartition into parts of sizes $p$ and $q$, $n=p+q$, and let $D$ be the digraph of Lemma~\ref{lem:orient}(a). Arc-disjoint directed cycles of $D$ extend, by a cycle decomposition of the Eulerian remainder, to a cycle decomposition of $D$; so by Lemma~\ref{lem:orient}, Conjecture~4 would give $\maxC(R)\ge e^2/(4pq)\ge e^2/n^2$, which is Conjecture~1(ii) for bipartite $R$ with the constant $1$ in place of $1/6$. Likewise their Conjecture~2~\cite[p.~195]{BS} (for every integer $k\ge2$, a bipartite Eulerian digraph with parts of sizes $p,q$ and more than $2pq/(k+1)$ arcs has a directed cycle of length at most $2k$), applied to $D$ with $k=\lfloor2pq/e\rfloor$, which is at least $2$ because $D$ has at most $pq$ arcs, would give an alternating cycle of length at most $2k\le4pq/e\le n^2/e$, which is Conjecture~1(i) for bipartite $R$ with $1$ in place of $3$.
\end{remark}

\section{Swap distance}\label{sec:dist}

\begin{proof}[Proof of Corollary~\ref{cor:B}]
Let $R=R(G_1,G_2)$, with $e=2H'$ edges. If $H'=0$, both bounds read $\dist\le0$. Otherwise Theorem~\ref{thm:A} gives $\maxC(R)\ge (2H')^2/(48n^2)=H'^2/(12n^2)$, and $\maxC(R)\ge(2H')^2/(12n^2)=H'^2/(3n^2)$ if $R$ is bipartite; $\maxC$ is an integer, so the ceilings may be taken, and Theorem~\ref{thm:identity} turns these into the two bounds. For a bipartite degree sequence, the difference of two bipartite realizations is bipartite and Theorem~\ref{thm:identity} holds for bipartite swaps~\cite[Sect.~4]{EKM}.
\end{proof}

If $G_1\ne G_2$, then $R$ has an alternating circuit; an alternating closed trail in a simple graph has at least $4$ distinct edges, and a simple graph on at most $3$ vertices has at most $3$ edges, so $n\ge4$. Every circuit of a maximum decomposition has length at most $\tfrac32(n-1)$~\cite[Thm.~3.4(ii)]{EKM}; lengths are even, so each is at most $f(n)$, and the $\maxC(R)$ circuits cover $2H'$ edges. With Theorem~\ref{thm:identity},
\begin{equation}\label{eq:linear}
\dist(G_1,G_2)\le H'-\max\{1,\lceil 2H'/f(n)\rceil\}\qquad(G_1\ne G_2).
\end{equation}
The first bound of Corollary~\ref{cor:B} is stronger than~\eqref{eq:linear} only when $H'>24n^2/f(n)$, which is $16n(1+O(1/n))$.

\begin{remark}[The dense bipartite range]\label{rem:dense}
Let $R$ be bipartite with parts of sizes $p$ and $q$, $p+q=n$, and let $D$ be the digraph of Lemma~\ref{lem:orient}(a). Shen and Yuster proved that a bipartite Eulerian digraph with parts of sizes $p,q$ and more than $2pq/3$ arcs has a directed cycle of length at most $4$~\cite[Thm.~1.1]{SY}, the case $k=2$ of Brualdi and Shen's Conjecture~2; in $D$, which has no $2$-cycles, it has length $4$. Deleting such cycles while more than $2pq/3$ arcs remain gives $\maxC(R)\ge(e-2pq/3)/4$, which exceeds $e^2/(12n^2)$ exactly when $e>n^2\big(3-\sqrt{9-8pq/n^2}\big)/2$, that is, $e>2(3-\sqrt7)\,pq$ for $p=q$; at $e=pq=n^2/4$ the two bounds are $pq/12$ and $pq/48$. Brualdi and Shen prove, by deleting directed $4$-cycles in the same way, that the interchange graph of $p\times q$ $0$-$1$ matrices with given line sums has diameter at most $(3+\sqrt{17})pq/16$~\cite[Thm.~2]{BS}, and Shen and Yuster, using their Theorem~1.1 in place of Brualdi and Shen's estimate, improve this to $5pq/12$~\cite[p.~2]{SY}; this is also what the deletion above gives, since $H'\le pq/2$ and $H'-(2H'-2pq/3)/4=H'/2+pq/6$. For even $p=q$ and $H'=pq/2$, the largest value (for odd $p=q$ every vertex of $R$ has even degree, so $e\le p(p-1)$), Corollary~\ref{cor:B} gives only $\dist\le pq/2-\lceil pq/48\rceil$, which is $23pq/48$ before rounding and exceeds $5pq/12$ for every even $p=q\ge4$ (at $p=q=2$ it gives $1<5/3$).
\end{remark}

\section{Long unsplittable circuits}\label{sec:long}

A \emph{block} of a graph is a maximal connected subgraph without a cut vertex. Here a \emph{cactus} is a connected graph in which every block is a cycle (the usual definition also allows blocks that are single edges). In a cactus, call a vertex lying in two blocks a \emph{joint}.

\begin{lemma}[Cactus lemma]\label{lem:cactus}
Let $R$ be a graph with at least one edge such that its edges, with their end vertices, form a cactus in which every vertex lies in at most two blocks and every block $B$ has length $|E(B)|\equiv c(B)\pmod 2$, where $c(B)$ is the number of joints on $B$. Then the edges of $R$ can be colored red and blue so that $R$ is balanced and $\maxC(R)=1$.
\end{lemma}

\begin{proof}
\emph{Coloring.} We color so that ($\ast$) at a joint $v$ the two edges of each block at $v$ have the same color and the two blocks at $v$ have different colors, and at every other vertex of degree $2$ the two edges have different colors. Going once around a block $B$, the color changes exactly at the $|E(B)|-c(B)$ vertices of $B$ that are not joints, an even number; so for every block $B$ and every prescribed color for the two edges of $B$ at one joint of $B$ (or for one edge, if $c(B)=0$), there is exactly one coloring of $E(B)$ that satisfies the conditions of ($\ast$) that concern $B$ alone. The graph whose nodes are the blocks and the joints, with a block adjacent to the joints on it, is a tree (the block--cut-vertex tree of the connected part). Root it at a block, color the root block as above, and color every other block $B$, reached from its parent block through the joint $v$, so that its two edges at $v$ get the color opposite to the two edges of the parent block at $v$. Every joint lies in exactly two blocks, one the parent of the other, so ($\ast$) holds everywhere. Then a joint has two red and two blue edges and every other non-isolated vertex one of each: $R$ is balanced.

\emph{The edge set of a closed trail is a union of blocks.} Let $X$ be the edge set of a closed trail; every vertex has even degree in $X$. Suppose $B$ is a block with $\emptyset\ne X\cap E(B)\ne E(B)$. Since $B$ is a cycle, some vertex $w$ of $B$ is incident with exactly one edge of $X\cap E(B)$. If $w$ is not a joint, $\deg_X(w)=1$, a contradiction. If $w$ is a joint, let $K$ be the component containing $w$ of the graph with edge set $E(R)\setminus E(B)$. No vertex of $K$ other than $w$ lies on $B$, since a path avoiding $E(B)$ between two vertices of $B$ would form, together with $B$, a $2$-connected subgraph larger than the block $B$. So every edge of $R$ at a vertex $u\ne w$ of $K$ lies in $K$, and $\deg_{X\cap E(K)}(u)=\deg_X(u)$ is even; by the handshake lemma $\deg_{X\cap E(K)}(w)$ is even too. The edges at $w$ lie in $B$ or in $K$, so $\deg_X(w)=1+\deg_{X\cap E(K)}(w)$ is odd, a contradiction.

\emph{$\maxC(R)=1$.} $R$ is balanced with an edge, so $\maxC(R)\ge1$. Suppose a decomposition into alternating circuits has at least two circuits, and let $X$ be the edge set of one of them: a nonempty proper subset of $E(R)$ and, by the previous paragraph, a union of blocks. Along a path in the block--cut-vertex tree from a block inside $X$ to a block outside $X$ there is a joint $v$ that lies on a block $B\subseteq X$ and on a block $B'$ with $E(B')\cap X=\emptyset$. Then the circuit passes through $v$ exactly once, using the two edges of $B$ at $v$, which have the same color by ($\ast$). An alternating circuit changes color at every passage, including the passage at its starting vertex, a contradiction. (The argument shows that every alternating circuit of $R$ uses all edges of $R$.)
\end{proof}

For a cactus with $T$ blocks in which every vertex lies in at most two blocks, the block--cut-vertex tree has $T+J$ nodes and $2J$ edges, so the number of joints is $J=T-1$, the number of vertices is $\sum_B|E(B)|-(T-1)$ and the number of edges is $\sum_B|E(B)|$.

\begin{definition}[The cacti $F_k$ and $C(n)$]\label{def:F}
For $k\ge1$, $F_k$ has \emph{center triangles} $\{s_{i-1},s_i,a_i\}$ for $i=1,\dots,k$ (consecutive center triangles share the vertex $s_i$), and a \emph{pendant triangle} (a triangle sharing exactly one vertex with the rest) at each of $s_0$, $s_k$, $a_1,\dots,a_k$. $F_0$ is the \emph{bowtie}: two triangles sharing one vertex $s_0$. For $n\ge4$ let
\begin{itemize}[leftmargin=2em,label=$\bullet$]
\item $C(4j+1)=F_{j-1}$ for $j\ge1$;
\item $C(4j+2)=F_{j-1}$ plus one isolated vertex, for $j\ge1$;
\item $C(4j+3)$, for $j\ge1$: choose a pendant triangle $vuw$ of $F_{j-1}$ with joint $v$, and replace it by a $5$-cycle through $v$ on four new vertices;
\item $C(4)$ = a $4$-cycle, and $C(4j)$, for $j\ge2$: choose a pendant triangle $vuw$ of $F_{j-2}$ with joint $v$, and replace it by a $4$-cycle $vxyz$ on new vertices $x,y,z$ together with a new pendant triangle at $y$.
\end{itemize}
In $F_0$ both triangles are pendant, with joint $s_0$, so the choice exists for every $j\ge1$; the counts below do not depend on it.
\end{definition}

So $C(5)$ is the bowtie and $C(9)=F_1$ is a triangle with a pendant triangle at each vertex. For example, in the bowtie with triangles $s_0ab$ and $s_0cd$, color $s_0a$, $s_0b$ and $cd$ red and $s_0c$, $s_0d$ and $ab$ blue, as in Lemma~\ref{lem:cactus}: every vertex is balanced, and $s_0abs_0cds_0$ is an alternating circuit through all $f(5)=6$ edges.

\begin{theorem}\label{thm:long}
Theorem~\ref{thm:C} holds. More precisely, for every $n\ge4$ the graph $C(n)$ (a cactus, plus one isolated vertex when $n\equiv2\pmod4$) satisfies the hypotheses of Lemma~\ref{lem:cactus}, has $n$ vertices and $f(n)$ edges, and so carries a balanced red-blue coloring with $\maxC=1$.
\end{theorem}

\begin{proof}
\emph{Upper bound.} If $R$ is balanced with $\maxC(R)=1$, its unique circuit in a maximum decomposition uses all $e$ edges, so $e\le\tfrac32(n-1)$ by \cite[Thm.~3.4(ii)]{EKM}; $e$ is even, so $e\le f(n)$.

\emph{Constructions.} In $F_k$ ($k\ge1$) each center triangle has three joints ($s_{i-1}$ and $s_i$ are shared with a neighboring center triangle or carry a pendant triangle, and $a_i$ carries one), each pendant triangle has one joint, and each vertex lies in at most two blocks; in $F_0$ both triangles have one joint. All blocks are triangles with an odd number of joints. $F_k$ has $T=2k+2$ blocks, hence $6k+6$ edges and $3(2k+2)-(2k+1)=4k+5$ vertices. So $C(4j+1)$ has $6j=f(4j+1)$ edges and $C(4j+2)$ has $4j+2$ vertices and $6j=f(4j+2)$ edges. In $C(4j+3)$ the $5$-cycle has one joint; it has $2j$ blocks, $6j+2=f(4j+3)$ edges and $6j+2-(2j-1)=4j+3$ vertices. In $C(4j)$, $j\ge2$, the $4$-cycle has two joints ($v$ and $y$) and the new pendant triangle one; there are $2j-2$ triangles and one $4$-cycle, so $T=2j-1$, the number of edges is $3(2j-2)+4=6j-2=f(4j)$ and the number of vertices is $6j-2-(2j-2)=4j$; $C(4)$ is a $4$-cycle with no joint and $4=f(4)$ edges. In each case every vertex lies in at most two blocks and the parity condition holds, so Lemma~\ref{lem:cactus} applies.

\emph{Realizations.} For a balanced red-blue graph $R$ on $[n]$ let $G_1$ be its red edges and $G_2$ its blue edges; they realize one degree sequence and $R(G_1,G_2)=R$. With $R=C(n)$ colored as in Lemma~\ref{lem:cactus}, $H'=f(n)/2$ and Theorem~\ref{thm:identity} gives $\dist=H'-1$.
\end{proof}

\section{Bounce chains}\label{sec:bc}

\begin{definition}[Bounce chain]\label{def:bc}
Let $r\ge1$ be odd and $t\ge2$. $\BC(r,t)$ has vertex classes $A,L_1,\dots,L_r,B$ with $|A|=|B|=t$, $|L_i|=t-1$ for odd $i$ and $|L_i|=t$ for even $i$. Its edges: all pairs inside $A$ (red), all pairs inside $B$ (blue), and all pairs between consecutive classes of the sequence $A=L_0,L_1,\dots,L_r,L_{r+1}=B$; the edges between $L_j$ and $L_{j+1}$ (\emph{junction} $j$) are blue for even $j$ and red for odd $j$. Since $r$ is odd, junction $0$ ($A$--$L_1$) is blue and junction $r$ ($L_r$--$B$) is red.
\end{definition}

\begin{lemma}\label{lem:bcbasic}
$\BC(r,t)$ is balanced, has $(r+2)t-(r+1)/2$ vertices and $(r+2)t(t-1)$ edges, and every alternating circuit of $\BC(r,t)$ has length divisible by $2r+4$.
\end{lemma}

\begin{proof}
A vertex of $A$ has $t-1$ red edges inside $A$ and $|L_1|=t-1$ blue edges; a vertex of $B$ has $t-1$ blue edges inside $B$ and $|L_r|=t-1$ red edges. A vertex of $L_i$ ($1\le i\le r$) sees the classes $L_{i-1}$ and $L_{i+1}$, which have equal sizes ($t$ if $i$ is odd, $t-1$ if $i$ is even), through junctions $i-1$ and $i$, which have different colors. So $\BC(r,t)$ is balanced. There are $(r+1)/2$ classes of size $t-1$ and $(r-1)/2$ of size $t$ among the $L_i$, so $n=2t+\tfrac{r+1}2(t-1)+\tfrac{r-1}2t=(r+2)t-\tfrac{r+1}2$; each of the $r+1$ junctions joins a class of size $t$ to one of size $t-1$, so $e=2\binom t2+(r+1)t(t-1)=(r+2)t(t-1)$.

Consider an alternating circuit as a cyclic sequence of edges. At a vertex of $L_i$ the edges of one color go to $L_{i-1}$ and those of the other color to $L_{i+1}$, so a circuit that reaches $L_i$ from one side leaves it to the other side. At a vertex of $A$ all red edges lie inside $A$ and all blue edges go to $L_1$: a circuit arriving from $L_1$ continues with one edge inside $A$ and then returns to $L_1$; similarly at $B$. Hence the cyclic sequence of edge types is periodic with period
\[
(\text{edge in }A,\ \text{junctions }0,1,\dots,r,\ \text{edge in }B,\ \text{junctions }r,r-1,\dots,0),
\]
of length $2r+4$, and the length of the circuit is a multiple of $2r+4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
By Lemma~\ref{lem:bcbasic} every circuit of an alternating decomposition has at least $2r+4$ edges, so $\maxC\le e/(2r+4)=t(t-1)/2$. It remains to decompose $E(\BC(r,t))$ into $t(t-1)/2$ alternating circuits of length $2r+4$.

Label $A=\{a_x\}$, $B=\{b_x\}$ and every class $L_i$ of size $t$ by $x\in\mathbb Z_t$, and every class of size $t-1$ by $c\in\mathbb Z_t\setminus\{0\}$. For $a\in\mathbb Z_t$ and $c\ne0$ let $P(a,c)$ be the path that starts at $a_a\in A$, visits the vertex $c$ in every odd class $L_i$ and the vertex $a+c$ in every even class $L_i$, and ends at $b_{a+c}\in B$. At junction $0$ it uses the edge $(a_a,c)$; at every other junction it uses the edge between $c$ (odd class) and $a+c$ (even class or $B$). The maps $(a,c)\mapsto(a,c)$ and $(a,c)\mapsto(c,a+c)$ are bijections from $\mathbb Z_t\times(\mathbb Z_t\setminus\{0\})$ onto the edges of the respective junction, so the $t(t-1)$ paths use every junction edge exactly once. The colors along $P(a,c)$ alternate (consecutive junctions have different colors), its first edge is blue and its last edge is red. As $(a,c)$ ranges, the pair (start label, end label) $=(a,a+c)$ ranges over all ordered pairs of distinct elements of $\mathbb Z_t$, each once.

For every unordered pair $\{x,y\}$ of distinct elements of $\mathbb Z_t$ let $W_{x,y}$ be the closed walk (the orders $(x,y)$ and $(y,x)$ give the same circuit, traversed in the opposite direction)
\[
a_x\ \xrightarrow{\ \text{red}\ }\ a_y\ \xrightarrow{\ P(y,\,x-y)\ }\ b_x\ \xrightarrow{\ \text{blue}\ }\ b_y\ \xrightarrow{\ P(x,\,y-x)\text{ reversed}\ }\ a_x .
\]
Its edges are distinct (the two paths are different and so edge-disjoint), and its colors alternate: red at $a_x a_y$, then $P(y,x-y)$ from blue to red, then blue at $b_xb_y$, then $P(x,y-x)$ backwards from red to blue, and the last edge (blue) and the first edge (red) differ. So $W_{x,y}$ is an alternating circuit of length $1+(r+1)+1+(r+1)=2r+4$. Over all pairs $\{x,y\}$, every edge inside $A$ and inside $B$ is used once, and every path $P(a,c)$ is used once, so every edge of $\BC(r,t)$ is used exactly once. Hence $\maxC=t(t-1)/2$, the shortest alternating circuit has length exactly $2r+4$, and Theorem~\ref{thm:identity} gives $\dist=\tfrac12(r+2)t(t-1)-\tfrac12t(t-1)=\tfrac12(r+1)t(t-1)$.
\end{proof}

A bipartite relative of the bounce chains is the blow-up of an alternating cycle.

\begin{definition}[$\Lambda(k,s)$]\label{def:lambda}
For even $k\ge4$ and $s\ge1$, $\Lambda(k,s)$ has classes $L_0,\dots,L_{k-1}$ of size $s$ (indices modulo $k$) and all $s^2$ edges between $L_i$ and $L_{i+1}$, red for even $i$ and blue for odd $i$.
\end{definition}

Every vertex has $s$ red and $s$ blue edges, $n=ks$, $e=ks^2$, and $\Lambda(k,s)$ is bipartite (even and odd classes). At a vertex of $L_i$ the edges to $L_{i+1}$ have one color and those to $L_{i-1}$ the other, so an alternating circuit keeps its direction around the cycle of classes and its length is a multiple of $k$; hence $\maxC(\Lambda(k,s))\le e/k=s^2$. Equality holds: numbering each class $1,\dots,s$, the $s^2$ cycles through vertex $x$ of every even class and vertex $y$ of every odd class ($x,y\in[s]$) are alternating and partition the edges. Oriented as in Lemma~\ref{lem:orient}(a), with the even classes on one side, every arc goes from $L_i$ to $L_{i+1}$; for $k\ge6$ this digraph, with parts of equal size, is the example of Brualdi and Shen after their Conjecture~2, which they note shows that Conjecture~4 is sharp~\cite[p.~195]{BS}.

\begin{remark}[Distance to Conjecture~1]\label{rem:far}
For fixed odd $r$, as $t\to\infty$, $\maxC(\BC(r,t))\,n^2/e^2=n^2/(2(r+2)^2t(t-1))\to\frac12$ and $(2r+4)e/n^2\to2$. As $n\to\infty$ and $t\to\infty$ the cacti $C(n)$ do better (at $n=8$, $\BC(1,3)$ has the smaller ratio $\maxC\,n^2/e^2=16/27$, against $16/25$ for $C(8)$): $\maxC\,n^2/e^2=n^2/f(n)^2$, which exceeds $4/9$ for every $n\ge4$ (as $f(n)<3n/2$) and tends to $4/9$ as $n\to\infty$, and every alternating circuit of $C(n)$ uses the whole edge set (proof of Lemma~\ref{lem:cactus}), of length $e=(f(n)^2/n^2)\cdot n^2/e$, where $f(n)^2/n^2\to9/4$. So the constant $1/6$ of Conjecture~1(ii) cannot be replaced by a constant larger than $4/9$, nor $3$ in Conjecture~1(i) by a constant smaller than $9/4$. With $\gamma$ the infimum of $\maxC(R)\,n^2/e^2$ over all $n$ and all balanced red-blue graphs $R$ with $n$ vertices and $e\ge1$ edges, Theorem~\ref{thm:A}(i) and the cacti give $1/48\le\gamma\le4/9$, and Conjecture~1(ii) says $\gamma\ge1/6$. For bipartite $R$, $\Lambda(k,s)$ has $\maxC=e^2/n^2$ and every alternating circuit of length divisible by $k=n^2/e$, so the bipartite infimum (over all $n$ and all bipartite $R$) lies between $1/12$ and $1$; Brualdi and Shen's Conjecture~4 would make it $1$ (Remark~\ref{rem:bs}).
\end{remark}

\section{Conjecture 2 as printed}\label{sec:conj2}

Throughout, ``as printed'' means as stated in arXiv:1205.2842v3, p.~13~\cite{EKM}; we have not compared this with the journal version.

For a balanced red-blue graph $R$ on $[n]$ the \emph{complement form} is the pair of graphs $G_1$ and $G_2$ obtained from $K_n$ by deleting the blue, respectively the red, edges of $R$. A vertex with red degree $\rho$ (equal to its blue degree) has degree $n-1-\rho$ in both, so they realize one degree sequence, and $R(G_1,G_2)=R$. Here $m=\binom n2-H'$, and if $\rho+1\le n-1-\rho$ at every vertex then $\min(d_i,n-d_i)=1+\rho_i$ and $m^*=n+2H'$.

\begin{corollary}\label{cor:conj2}
Corollary~\ref{cor:E} holds. Explicitly:
\begin{enumerate}[(i)]
\item For every $n\ge12$, the complement form of $C(n)$ violates printed Conjecture~2(i).
\item The complement form of $\BC(11,12)$, on $n=150$ vertices, violates printed Conjecture~2(ii), and so does the complement form of $\Lambda(30,s)$, on $n=30s$ vertices, for every integer $s\ge9$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) By Theorem~\ref{thm:long} the complement form of $C(n)$ has $H'=f(n)/2$ and $\dist=H'-1$, and $m=\binom n2-H'$. Printed Conjecture~2(i) says $H'-1\le H'-H'm/(3n^2)$, i.e.\ $H'm\le3n^2$. At $n=12$, $f(12)=16$, $H'=8$, $m=66-8=58$ and $H'm=464>432=3n^2$ (so $\dist=7>8(1-58/432)=187/27$). For $n\ge13$: $f(n)$ is an integer with $2f(n)>3(n-1)-4=3n-7$, so $2f(n)\ge3n-6$ and $H'\ge3(n-2)/4$; also $H'\le3(n-1)/4\le n$, so $m\ge n(n-1)/2-n=n(n-3)/2$. Hence $H'm\ge\tfrac38n(n-2)(n-3)>3n^2$, because $(n-2)(n-3)-8n=n^2-13n+6>0$ for every $n\ge13$.

(ii) $\BC(11,12)$ has $n=13\cdot12-6=150$, $e=13\cdot12\cdot11=1716$, $H'=858$, and by Theorem~\ref{thm:D} $\maxC=66$ and $\dist=792$. In complement form $m=\binom{150}2-858=10317$; red degrees are at most $t=12$, so $m^*=n+2H'=1866$, and $m^*(\tfrac12-m/(6n^2))=1866\cdot\tfrac{57183}{135000}=\tfrac{5927971}{7500}<791<792$.

For $\Lambda(k,s)$ in complement form every degree is $n-1-s$ with $n=ks$, so $m=n(n-1-s)/2$ and, as $s+1\le n-1-s$, $m^*=n(s+1)$. The right-hand side of printed Conjecture~2(ii) is
\[
n(s+1)\Big(\frac12-\frac{n-1-s}{12n}\Big)=\frac{(s+1)(5ks+s+1)}{12},
\]
while $\dist\ge H'-s^2=(k-2)s^2/2$. So the conjecture fails as soon as $6(k-2)s^2>(s+1)(5ks+s+1)$, i.e.\ $(k-13)s^2-(5k+2)s-1>0$. For $k=30$ this is $s(17s-152)-1>0$, which holds for every $s\ge9$ (at $s=9$ the left side is $8$, and $s(17s-152)$ increases for $s\ge5$).

With $m$ replaced by $e=2H'$ these examples satisfy both inequalities: for $C(n)$, $2H'^2/(3n^2)\le1$ as $H'<n$, and $(n+2H')(\tfrac12-\tfrac{2H'}{6n^2})>H'$; for $\BC(11,12)$, $66\ge e^2/(6n^2)$ and $792<1866(\tfrac12-\tfrac{1716}{135000})$; for $\Lambda(30,s)$, $s^2\ge s^2/6$ and $\dist=14s^2<\tfrac{89}6s(s+1)$.
\end{proof}

\begin{remark}[Small $n$]\label{rem:small}
For $1\le n\le11$ printed Conjecture~2(i) holds for every pair of realizations. For $H'=0$ both sides are $0$. For $H'\ge1$, \eqref{eq:linear} and Corollary~\ref{cor:B} give $\dist\le D(H'):=H'-\max\{1,\lceil2H'/f(n)\rceil,\lceil H'^2/(12n^2)\rceil\}$, while the right-hand side of Conjecture~2(i) is at least $H'(1-(\binom n2-H')/(3n^2))$, since $m\le\binom n2-H'$ (the blue edges are non-edges of $G_1$); and $H'\le\tfrac n2\lfloor\tfrac{n-1}2\rfloor$. A computer check in exact rational arithmetic over all $4\le n\le11$ and all integers $1\le H'\le\tfrac n2\lfloor\tfrac{n-1}2\rfloor$ finds no $H'$ at which a violation is possible (for $n\le3$ every balanced red-blue graph is empty). For $1\le n\le20$ printed Conjecture~2(ii) holds: if $k$ vertices carry an edge common to $G_1$ and $G_2$, then $\min(d_i,n-d_i)\ge\rho_i+1$ at those vertices and $\ge\rho_i$ elsewhere, so $m^*\ge2H'+k$, while $m\le\min\{H'+\binom k2,\binom n2-H'\}$; the right-hand side of Conjecture~2(ii) decreases in $m$ and increases in $m^*$, and a computer check in exact rational arithmetic confirms $D(H')\le\min_{0\le k\le n}(2H'+k)\big(\tfrac12-\min\{H'+\binom k2,\binom n2-H'\}/(6n^2)\big)$ for all $4\le n\le20$ and all integers $1\le H'\le\tfrac n2\lfloor\tfrac{n-1}2\rfloor$. So the least $n$ at which printed Conjecture~2(ii) fails lies between $21$ and $150$.
\end{remark}

\section*{AI use statement}

AI systems are not authors. The author directed the work and is responsible for this note. The results, proofs and text were produced by Anthropic's Claude models through Claude Code. Claude Sonnet 5.5 found a first counterexample to printed Conjecture~2(i); Claude Opus 5.5 found the other results and drafted this text. Proofs and arithmetic were re-checked by separate Claude Opus 5.5 and Claude Sonnet 5.5 instances, and a fresh instance read the note as a referee; their corrections were applied. An OpenAI model, run through the Codex command-line tool, read a pre-publication draft; every item it raised was checked, and the confirmed ones were repaired. A Google Gemini model read the near-final note as a referee; each point it raised was checked at its line, and the one wording error was repaired. These checks are not peer review.

\end{document}